\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,62,100}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Principal polarizations on squares and small powers of abelian varieties},pdfauthor={Huimin Zheng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathcal A}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Mat}{\operatorname{Mat}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{\bfseries Principal polarizations on squares and small powers of abelian varieties}
\author{\href{https://orcid.org/0009-0004-8605-2713}{Huimin Zheng}\thanks{Submitting contributor. The mathematical work and writing were AI-generated. The contributor has not verified the proofs. See the disclosure at the end.}}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a principally polarized abelian variety over a subfield of the complex numbers, we give a polynomial lower bound for the number of principal polarizations on its square in terms of the trace discriminant of its endomorphism ring. We assume the Riemann hypothesis for Dedekind zeta functions of bounded degree. The polarizations lie in the genus of the product, even for totally real multiplication. For an arbitrary abelian variety over a number field we bound the exponent of a minimal polarization kernel by counting principally polarized quotients of the fourth power. This reduces the largest auxiliary dimension in a counting argument of Goel from $24g$ to $4g$. Finally, over any field of characteristic zero a fourth power is isogenous to a principally polarized variety. We give sharp examples, including an abelian surface over $\Q$ for which precisely the powers divisible by four have this property over $\Q$.
\end{abstract}

\section{Three questions about powers}
All polarizations over a field are homomorphisms defined over that field which geometrically come from ample line bundles. Isomorphisms and isogenies preserve the origin. A principally polarized abelian variety will be called a ppav.

Let $A/F$ have dimension $g\ge1$, where $F\subseteq\C$. Write $\pi_F(A)$ for the number of principal polarizations up to pullback by $F$-automorphisms. On the order $\OO=\End_F(A)$ take the trace $\tau$ on $H_1(A(\C),\Q)$ and put
\[
 s=\operatorname{rank}_{\Z}\OO,\qquad
 \delta=\delta(A/F)=|\det(\tau(b_i b_j))_{i,j=1}^s|
\]
for any integral basis. We distinguish three uses of a power of $A$.

\paragraph{Counting on a fixed square.}
Let $(A,\lambda)/F$ be principally polarized. Use $*$ for its Rosati involution, combined with transpose on matrices. Put $D=\OO\otimes\Q$, $\OO_\ell=\OO\otimes\Z_\ell$, and $\mu=\lambda\times\lambda$. Let $U_2(A/F)$ count the classes on $A^2$ admitting a representative $\mu H$ with
\begin{equation}\label{genus}
 H=T^*T,\quad T\in\GL_2(D),\qquad
 H=S_\ell^*S_\ell,\quad S_\ell\in\GL_2(\OO_\ell)\quad\text{for every prime }\ell .
\end{equation}
Thus we count within one rational and integral local isometry class.

\begin{theorem}\label{square}
Let $(A,\lambda)/F$ be a principally polarized abelian variety of dimension $g$. Assume ERH for Dedekind zeta functions of number fields of degree at most $2(2g)!$. For $s\ge2$,
\[
 \pi_F(A^2)\ \ge\ U_2(A/F)\ \gg_g\
 \frac{\delta^{1/(2s(s-1))}}{\log(2\delta)}.
\]
For all $s$, writing $r_g=2g^2$, one has $\pi_F(A^2)\ge c_g\delta^{1/(4r_g(r_g-1))}$ with $c_g>0$. The constants are effective.
\end{theorem}

This gives an affirmative answer under ERH to Goel's Open Question 7.2 \cite{Goel}. His comparison on the cube uses three coordinates. On two coordinates a difficulty arises when the order has few skew elements. We use spectral idempotents at split primes and detect equivalences by a projection onto a proper subalgebra. The field $F$ need not be a number field. ERH enters only in selecting primes in Lemma~\ref{primes}.

\paragraph{Counting quotients.}
Write $\A_h(N)$ for full symplectic level $N$ over $\Q(\zeta_N)$, with the Weil pairing normalized by $\zeta_N$. A \emph{fieldwise bound} for a fixed space $X$ means an upper bound $C_X(u)$ for $\#X(L)$ for each number field $L$ containing the base field with $[L:\Q]\le u$. We never count the union over such fields.

\begin{theorem}\label{reduction}
Fix $g,d$ and a power $N$ of $3$ with $N>48g$. Let $A/K$ be any abelian $g$-fold with $[K:\Q]\le d$. Let $\lambda$ have least degree among all geometric polarizations on $A$ and let $m=\exp\ker\lambda$.
\begin{enumerate}
\item Fieldwise bounds for $\A_{4g}(N)$ bound $m$ uniformly. In their place one may use the two fixed spaces $\cQ_{g,q}(N)$ of Section~\ref{markings}, each of dimension at most $g(2g-1)$.
\item If $\lambda$ and a Lagrangian of its kernel are defined over an extension of $K$ of degree at most $b_0$, fieldwise bounds for $\A_{3g}(N)$ suffice. With two complementary Lagrangians over that extension, $\A_{2g}(N)$ suffices. The bounds may then also depend on $b_0$.
\item Once $m$ is bounded, fieldwise bounds for $\A_{3g}(N)$ bound both $\delta(A/\overline K)$ and $\delta(A/K)$. Under the ERH of Theorem~\ref{square} one may use $\A_{2g}(N)$ for this last step.
\end{enumerate}
The reductions are effective given effective point bounds.
\end{theorem}

Part (1) counts many different kernels on one fixed source over a common field. Together with the cube comparison this lowers the maximum dimension of the auxiliary abelian varieties in \cite[\S6, proof of Theorem 1.2]{Goel} from $24g$ to $4g$. The marked spaces still parametrize abelian varieties of dimension $4g$. We leave open a reduction for arbitrary $A$ using only $\A_{3g}(N)$, as suggested by the dimension question in \cite[Open Question 7.3]{Goel}.

\paragraph{Existence up to isogeny.}
Here the result is unconditional. Say that a positive integer $r$ is \emph{admissible} over $k$ for $A$ if $A^r$ is $k$-isogenous to a ppav over $k$.
\begin{theorem}\label{sharp}
Every multiple of four is admissible for every abelian variety over every field of characteristic zero. In each of the following cases there are examples for which precisely the multiples of four are admissible.
\begin{enumerate}
\item Over $\Q$, in every dimension $g\ge2$.
\item For each $B\ge1$, over a finitely generated extension $k/\C$ in any prescribed dimension $g\ge2$, simultaneously over all $L/k$ of degree at most $B$.
\item For each $B\ge1$, over $\Q$ in a dimension depending on $B$, simultaneously over all number fields of degree at most $B$.
\end{enumerate}
\end{theorem}

The last two assertions have different quantifiers. They do not rule out a bounded extension depending on the dimension and base degree for abelian varieties over number fields. They constrain one way of constructing auxiliary objects. They give no obstruction to a direct discriminant estimate.

Zarhin's construction gives a principal polarization on $(A\times A^\vee)^4$ \cite{Zarhin}. We use a graph of a norm congruence after changing the source within its isogeny class. For earlier minimal-polarization arguments see \cite[\S3.4]{BK}. Our arithmetic examples use the augmentation lattices and invariant-form method of Silverberg and Zarhin \cite[\S\S3,5--6]{SZ}. The extra restriction on the power comes from comparing two self-dual lattices at one prime, together with determinant constraints at other primes. This concerns all possible pullbacks of principal polarizations.

\section{A projection that separates polarizations}\label{squaresec}
The real homology of $(A,\lambda)$ carries the Euclidean metric of its Riemann form and complex structure. In this metric $*$ is the adjoint. Use
\[
 \langle u,v\rangle=\tau(u^*v),\qquad \norm{u}^2=\langle u,u\rangle .
\]
This is the Hilbert--Schmidt norm, hence submultiplicative. Since $\lambda$ is principal, $*$ preserves $\OO$. The Gram determinant of $\OO$ is $\delta$, because applying $*$ to a basis changes its determinant by a sign. Nonzero lattice vectors have norm at least one. The real algebra $D_{\R}$ acts faithfully by complex linear maps, so $s\le 2g^2$. Throughout this section we can assume $s\ge2$ and $\delta$ sufficiently large in terms of $g$.

\subsection{A proper subalgebra}
Set
\[
 R=(\delta/(4g))^{1/(s(s-1))},\qquad
 X=\frac{\sqrt R}{4(4g)^{1/4}} .
\]
Let $S$ be the unital rational algebra generated by the elements of $\OO$ of norm at most $R$. It is $*$-stable. Let $P:D\to S$ denote orthogonal projection, also applied to columns entrywise. As the adjoint of left multiplication by $a$ is left multiplication by $a^*$, we have
\begin{equation}\label{linear}
 P(az)=aP(z)\qquad(a\in S,\ z\in D).
\end{equation}

\begin{lemma}\label{subalgebra}
$S$ is proper. There exist $x\in\OO\setminus S$ with $x^*=\pm x$, $\norm{x}\ll_g\sqrt\delta$, and a positive integer $b\ll_g\delta^3$ such that, for $\ell\nmid b$ and $S_\ell^0=S_{\Q_\ell}\cap\OO_\ell$,
\[
 P(\OO_\ell)\subset S_\ell^0,\qquad x\notin S_\ell^0+\ell\OO_\ell .
\]
\end{lemma}
\begin{proof}
Let $t=\dim S$. The spans of words of length at most $j$ strictly increase until they are all of $S$, since equality at one step implies stability under the generators. Choose a basis of words $w_1=1,w_2,\ldots,w_t$ with $w_i$ of length at most $i-1$. Since $R\ge1$, Hadamard's inequality bounds its Gram determinant by
\[
 1\le G\le 2g\prod_{i=2}^t R^{2(i-1)}
       =2gR^{t(t-1)}\le\delta/2 .
\]
If $t=s$, the determinant would be at least $\delta$ by the index formula. For $\ell\nmid G$ the Gram system for $P$ has integral inverse, so $P(\OO_\ell)$ is the $\Z_\ell$-span of the words, equal to $S_\ell^0$.

Minkowski's second theorem and the lower bound one on the first minimum give $s$ independent vectors of norm $\ll_g\sqrt\delta$. Choose one, $y$, outside $S$. At least one of $y+y^*$ and $y-y^*$ is outside $S$. Take it for $x$. The enlarged Gram determinant $G'$ satisfies $1\le G'\le G\norm{x}^2\ll_g\delta^2$. For $\ell\nmid GG'$ the enlarged list remains independent modulo $\ell$, proving the claim with $b=GG'$.
\end{proof}

\subsection{Small primes}
When $x^*=-x$ put $M=\Q(i)$ and $d_x=1$. Otherwise let $f$ be the minimal polynomial of $x$, let $M$ be its splitting field with $i$ adjoined and set $d_x=|\disc(f)|$. In this case $f$ is monic integral, separable of degree at most $2g$, with real roots bounded in absolute value by $\norm{x}$. Indeed $x$ preserves integral homology and is self-adjoint for the Euclidean metric.

\begin{lemma}\label{primes}
Under the ERH in Theorem~\ref{square}, there are $\gg_g X/\log X$ primes $\ell$ in $(X,2X]$ splitting completely in $M$ and not dividing $6bd_x$.
\end{lemma}
\begin{proof}
The extension is Galois of degree $n\le 2(2g)!$. With $\Delta_M$ its absolute discriminant,
\[
 \log(2d_x\Delta_M)\ll_g\log(2\delta).
\]
For $d_x$ use the product of root differences. For $\Delta_M$ take an integral linear combination of the roots and $i$ separating all embeddings. Coefficients between $0$ and $\binom n2$ suffice, since each pair of embeddings forbids at most a fraction $1/(1+\binom n2)$ of this grid. The resulting integral generator has conjugates $\ll_g1+\sqrt\delta$. Its polynomial discriminant is divisible by $\Delta_M$.

For the prime ideal Chebyshev function, the ERH estimate of Greni\'e and Molteni \cite[Corollary 1.2]{GM} gives, for $u\ge100$,
\[
 |\psi_M(u)-u|\ll \sqrt u\log(2u)\big(\log(2\Delta_M)+n\log(2u)\big).
\]
In the difference at $2X$ and $X$ the error is $o_g(X)$, effectively, since $X$ is a positive power of $\delta$ times a constant and there are only finitely many $s$. Terms with residue degree times power at least two contribute $O_g(\sqrt X\log X)$ by summing over rational primes up to $\sqrt{2X}$. Among the remaining terms those over primes dividing $6bd_x\Delta_M$ contribute $O_g(\log(2\delta))$. Each remaining degree-one prime lies over a completely split prime, with total weight $n\log\ell$ per rational prime.
\end{proof}

\subsection{Changing a local lattice}
Fix such an $\ell$. Write $D_\ell=D\otimes\Q_\ell$, and use right-module columns $L_\ell=\OO_\ell^2$. The projection is only required to be $\Q_\ell$-linear and to satisfy \eqref{linear}.
\begin{lemma}\label{move}
There is a product $U$ of elementary matrices over $D_\ell$ such that
\[
 U^*U=1,\qquad \ell U,\ell U^{-1}\in\Mat_2(\OO_\ell),\qquad
 P(UL_\ell)\not\subset UL_\ell .
\]
\end{lemma}
\begin{proof}
Choose $i\in\Z_\ell$ with $i^2=-1$. The columns $(1,i)^t,(1,-i)^t$, after scaling one by a unit, form $Q\in\SL_2(\Z_\ell)$ with $Q^tQ$ a unit times $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. We construct a hyperbolic isometry $V$ and put $U=QVQ^{-1}$. The scalar matrix entries of $Q$ commute with $P$.

If $x^*=-x$, take the upper transvection $V=E_{12}(x/\ell)$, where $E_{ij}(z)=1+ze_{ij}$. It preserves the hyperbolic form. Stability under $P$ applied to $(x/\ell,1)^t$ would give $P(x)-x\in\ell\OO_\ell$, contradicting Lemma~\ref{subalgebra}.

If $x^*=x$, the roots $\alpha$ of $f$ in $\Z_\ell$ have unit pairwise differences. The polynomials
\[
 e_\alpha=\prod_{\beta\ne\alpha}\frac{x-\beta}{\alpha-\beta}
\]
give self-adjoint integral idempotents. Since $x=\sum_\alpha\alpha e_\alpha$, some $e=e_\alpha$ is outside $S_\ell^0+\ell\OO_\ell$. Put
\[
 u=1-e+\ell e,\quad u^{-1}=1-e+\ell^{-1}e,\qquad V=\diag(u,u^{-1}).
\]
This is a hyperbolic isometry. If $VL_\ell$ were stable under $P$, the test vectors $(1-e,0)^t,(0,e/\ell)^t$ would give
\[
 eP(1-e)\equiv0,\qquad (1-e)P(e)\equiv0\pmod{\ell\OO_\ell}.
\]
Indeed the first coordinate must lie in $u\OO_\ell$ and the second in $u^{-1}\OO_\ell$. As $P(1)=1$, these imply $P(e)\equiv e$, a contradiction.

The denominator assertions follow from the formulas. For any unit $a$ put $w(a)=E_{12}(a)E_{21}(-a^{-1})E_{12}(a)$. Then $V=w(u)w(-1)$ in the second case, and $Q$ is elementary-generated by elimination over $\Z_\ell$.
\end{proof}

\subsection{Returning to the given square}
The additive subgroup $\OO[1/\ell]$ is dense in $D_\ell$. Approximate only the off-diagonal parameters of the elementary factors by elements of $\OO[1/\ell]$ in Lemma~\ref{move} so that their product $T_\ell$ belongs to the open coset $U\GL_2(\OO_\ell)$. Then
\[
 T_\ell\in\GL_2(\OO[1/\ell]),\qquad
 \ell T_\ell,\ell T_\ell^{-1}\in\Mat_2(\OO).
\]
The latter assertion follows locally at every prime. Set $H_\ell=T_\ell^*T_\ell$. At $\ell$ use the factor $U^{-1}T_\ell$ in \eqref{genus}, and elsewhere use $T_\ell$. Thus $H_\ell$ is an integral unit. The symmetric isomorphism $\mu H_\ell$ is a polarization, since its multiple by $\ell^2$ is the pullback of $\mu$ by the isogeny $\ell T_\ell$. Indeed over the algebraic closure the symmetric homomorphism comes from a line bundle whose $\ell^2$-th power is ample, hence the bundle itself is ample \cite{Conrad}. All maps defining it are over $F$.

If distinct primes $\ell,q$ gave equivalent polarizations, we would have $H_\ell=f^*H_q f$ for $f\in\GL_2(\OO)$. The matrix $W=T_q f T_\ell^{-1}$ is unitary, and each entry $w$ satisfies
\[
 \ell q w\in\OO,\qquad
 \norm{\ell q w}\le 4X^2\sqrt{4g}=R/4 .
\]
Here the squared Hilbert--Schmidt norm of $W$ is $4g$. Thus every entry lies in $S$. By \eqref{linear} the matrix commutes with $P$, yet at $\ell$ it carries $UL_\ell=T_\ell L_\ell$ onto the $P$-stable lattice $L_\ell$. This contradicts Lemma~\ref{move}.

Lemma~\ref{primes} now proves the first estimate. For bounded $\delta$ use the product polarization. If $s=1$ then $\OO=\Z$ and $\delta=2g$. Absorbing the logarithm into half the uniform exponent proves Theorem~\ref{square}.

\section{Counting kernels of polarized isogenies}\label{kernels}
We prove the first two parts of Theorem~\ref{reduction}. A Lagrangian in a finite group with a perfect alternating pairing is a subgroup equal to its orthogonal complement. We write the pairings additively and use geometric points with their Galois action. Over an algebraic closure the polarization descent criterion \cite[Proposition 16.8]{Milne} says that an isotropic subgroup of the polarization kernel gives a polarized quotient. The quotient polarization is principal exactly for a Lagrangian, by degrees. For a stable subgroup, the descended polarization homomorphism is defined over the ground field by uniqueness.

Write $D_0=\ker\lambda$. The lattice $\Hom_{\overline K}(A,A^\vee)$ has rank at most $4g^2$ and finite Galois image, since a finite set of generators is defined over a finite extension. The kernel of reduction modulo $3$ in an integral general linear group is torsion-free. Thus we can define $\lambda$ over a field $K_0/K$ of degree at most
\[
 B_g=|\GL_{4g^2}(\F_3)|.
\]
Write $b_0=B_g$ in the general case, and otherwise take $K_0$ as in part (2) with the specified $b_0$.

\subsection{Controlling repetitions}
\begin{lemma}\label{packing}
Fix $k$ and $\Lambda=\diag(c_1\lambda,\ldots,c_k\lambda)$, with $1\le c_i\le3$ integers. At most
\[
 M_{g,k}=\left\lceil1+2\sqrt{6g}\right\rceil^{4k^2g^2}
\]
Lagrangians in $\ker\Lambda$ can give the same geometric polarized quotient up to isomorphism.
\end{lemma}
\begin{proof}
Fix the target $(P,\mu)$. The form
\[
 Q(u)=\tau_A(\lambda^{-1}u^\vee\mu u)
\]
on $\Hom_{\overline K}(A,P)$ is positive definite of rank at most $4kg^2$, by the polarized homology metrics. For nonzero $u$, the operator $T=\lambda^{-1}u^\vee\mu u$ is positive semidefinite with a positive eigenvalue. If $Q(u)<1$, every eigenvalue is less than one. Then $\lambda-u^\vee\mu u$ is an integral polarization of degree $\deg\lambda\det(1-T)$ strictly between zero and $\deg\lambda$. This contradicts the choice of $\lambda$ on the fixed geometric source.

Each column $f_i$ of an isogeny $f:A^k\to P$ with $f^*\mu=\Lambda$ has $Q(f_i)=2gc_i\le6g$. Open balls of radius $1/2$ about the possible columns are disjoint. Comparison with the ball of radius $\sqrt{6g}+1/2$ and multiplication over $k$ columns give the stated bound. After identifying each target with $(P,\mu)$ the columns determine the kernel.
\end{proof}

\subsection{Two local choices}
For $(q,c)=(2,1)$ or $(3,3)$ put $D'= (D_0)_{q'}$, the prime-to-$q$ part, and write $m_q=\exp D'$. Thus $m=\operatorname{lcm}(m_2,m_3)$. The prime-to-$q$ part of $\ker(c\lambda)$ is also $D'$, with pairing $c$ times the original pairing, as follows from the Riemann form.

For the $q$-primary part $G$ of $\ker\Lambda$ use the fully invariant subgroup
\[
 S=\sum_{j\ge1}(q^jG\cap G[q^j]).
\]
In a hyperbolic block $U=(\Z/q^a)^2$ the two groups $S,S^\perp$ have components $q^{\lceil a/2\rceil}U,q^{\lfloor a/2\rfloor}U$ respectively. This follows by evaluating the sum blockwise in the elementary-divisor decomposition of the alternating pairing. In particular $S\subset S^\perp$ and $S^\perp/S$ is symplectic of dimension at most $2kg$ over $\F_q$ (with values in the roots of unity of order dividing $q$). After extension of degree at most $|\GL_{2kg}(\F_q)|$ we can take the inverse image of a Lagrangian there. Fix this single Lagrangian $G_0\subset G$ for the whole construction at $q$.

\begin{lemma}\label{norm}
For any $n\mid m_q$ the solutions modulo $m_q$ of $a^2+b^2\equiv-c$ have at least $\varphi(n)\ge\sqrt{n/2}$ distinct reductions modulo $n$.
\end{lemma}
\begin{proof}
For an odd prime power $\ell^v\parallel n$ the number is $\ell^{v-1}(\ell-\chi_\ell(-1))$ with $\chi_\ell$ the quadratic character. This follows from the norm in the split or nonsplit quadratic algebra modulo $\ell$ and smooth lifting, since $c$ is a unit. If $2\mid n$, then $c=3$. For $v\ge2$ use each class $b\equiv2\bmod4$ modulo $2^v$ and lift it to $\Z_2$. The unit $-3-b^2$ is $1\bmod8$, hence has two opposite odd square roots, still distinct modulo $2^v$. This gives $2^{v-1}$ liftable solutions. Modulo $2$ take one. Combining by the Chinese remainder theorem, including choices at the other primes of $m_q$, proves the first inequality. The second follows by multiplying the prime-power inequalities, losing a factor $\sqrt2$ only at $2$. For $n=1$ count one class.
\end{proof}

\subsection{Four copies and one field for each family}
On $A^4$ take $\Lambda=\diag(\lambda,\lambda,c\lambda,c\lambda)$. Write a pair of coordinates formally as $x+iy$ and write $\bar z$ for reflection in the second coordinate. For each solution $t=a+ib$ of Lemma~\ref{norm} modulo $m_q$ put
\[
 L_t=\{(tw,w): w\in(D')^2\},\qquad P_t=A^4/(G_0\oplus L_t).
\]
The transpose times the matrix of $t$ is $(a^2+b^2)1_2$. This proves isotropy, and the order gives maximality. The graphs are distinct because $D'$ has exponent $m_q$. They are defined over $K_0$. Denote the induced principal polarizations by $\mu_t$.

A single extension for all $t$ is essential. If $q=3$, first quotient by $G_0$. The remaining isogenies have degree prime to $3$, so all $P_t[N]$ are isomorphic as Galois modules. If $q=2$, first quotient by $L_t$. The integral shear $(z,w)\mapsto(z-tw,w)$ sends the graph to the second factor subgroup $0\times(D')^2$. The unpolarized quotients are therefore all isomorphic, and the subsequent isogenies of $2$-power degree do not change the $N$-torsion. Trivialize just one of these modules and adjoin $\zeta_N$. Symplectic bases may now be chosen individually. The common field has absolute degree at most
\begin{equation}\label{degrees}
 u_{q,k}=db_0\,|\GL_{2kg}(\F_q)|\,\varphi(N)|\GL_{2kg}(\Z/N)|,\qquad k=4 .
\end{equation}
For $C_{q,k}=C_{\A_{kg}(N)}(u_{q,k})$ we obtain
\begin{equation}\label{four}
 \sqrt{m_q/2}\le M_{g,4}C_{q,4},\qquad
 m\le 4M_{g,4}^{4}C_{2,4}^{2}C_{3,4}^{2}.
\end{equation}
Indeed each geometric polarized isomorphism class gives at least one distinct level point, and Lemma~\ref{packing} bounds the repetitions.

\subsection{Three copies given a Lagrangian}
Suppose $H=H^\perp\subset D_0$ is defined over $K_0$. Write $H'=H_{q'}$ and $e=\exp(D'/H')=\exp H'$ by duality. Then $m_q\mid e^2$. Take $\Lambda=\diag(\lambda,\lambda,c\lambda)$. With the same congruence as before set
\[
 v=(a,b,1)^t,\qquad w=(-b,a,0)^t,\qquad L_{a,b}=vD'+wH'.
\]
The two columns are orthogonal for $\diag(1,1,c)$ and $v$ is isotropic modulo $m_q$. The last coordinate makes the sum direct and $a^2+b^2$ is a unit modulo $m_q$, so $w$ is injective on $H'$. Thus $L_{a,b}$ is isotropic of order $|D'|^{3/2}$. Modulo $(H')^3$ its image is the graph on $D'/H'$ with coefficients $a,b$. Equality of two graphs forces equality of both coefficients modulo $e$. This gives at least $\varphi(e)\ge m_q^{1/4}/\sqrt2$ distinct kernels.

Append the fixed $G_0$. For $q=3$ use the preceding common-field argument. For $q=2$ take the integral matrix with columns $v,w,(0,0,1)^t$. Its determinant $a^2+b^2$ can be chosen prime to $3$, automatically if $3\mid m_q$ and by adjusting lifts otherwise. It carries $D'\times H'\times0$ isomorphically to $L_{a,b}$ and induces an isogeny between the corresponding quotients of degree $(a^2+b^2)^{2g}$, prime to $3$. This suffices for \eqref{degrees} with $k=3$. Hence
\begin{equation}\label{three}
 m_q\le4(M_{g,3}C_{q,3})^4,\qquad m\le m_2m_3 .
\end{equation}
For instance, if every elementary divisor of $\lambda$ has even valuations outside a fixed finite set of primes, the subgroup $S$ above is already Lagrangian at every prime outside that set. Inside it, trivializing the finitely many residual symplectic spaces costs bounded degree.

\subsection{Two copies and the intersection of two Lagrangians}\label{twolag}
Suppose $H_1,H_2$ are two Lagrangians over $K_0$. Let
\[
 J=H_1\cap H_2,\qquad J^\perp/J=U\oplus V,\quad U=H_1/J,\quad V=H_2/J.
\]
Indeed $J^\perp=H_1+H_2$, by perfect duality. The two summands are perfectly paired and have common exponent $e$. In $(J^\perp/J)^2$ take
\[
 (1,t)^t U+(-t,1)^t V,\qquad 0\le t<e .
\]
These are Lagrangians for the product pairing by orthogonality of the coefficient vectors and their orders. Projection to $U^2$ distinguishes them. Their inverse images $L_t$ in $(J^\perp)^2$ are Lagrangians of $D_0^2$.

The matrix $\left(\begin{smallmatrix}1&-t\\ t&1\end{smallmatrix}\right)$ has determinant $1+t^2$ prime to $3$. It maps the $3$-primary part of $H_1\times H_2$ onto that of $L_t$, since it is invertible on the $3$-part of $J^2$ and gives the displayed image modulo $J^2$. Quotient by these primary parts first. The induced isogenies from the fixed quotient and all subsequent isogenies are prime to $3$. With $u=db_0\varphi(N)|\GL_{4g}(\Z/N)|$ we get
\begin{equation}\label{two}
 e\le M_{g,2}C_{\A_{2g}(N)}(u),\qquad m\mid e(\exp J)^2.
\end{equation}
The divisibility uses the filtration $J\subset J^\perp\subset D_0$, whose outer factors are dual. In particular $m=e$ when $J=0$. Formula \eqref{two} also works for bounded intersection exponent.

\section{The counting spaces and the discriminant}\label{markings}
\subsection{Two endomorphisms on the fourfold quotients}
For the two pairs $(q,c)$ of Section~\ref{kernels} write
\[
 I(z,w)=(iz,iw),\qquad J(z,w)=(-c\bar w,\bar z).
\]
These are integral matrices on $A^4$ with $I^2=-1$, $J^2=-c$, $IJ=-JI$. Both are skew-adjoint for $\Lambda$. They preserve $\ker\Lambda$ by the adjoint relation. They preserve the graph $L_t$ since $i$ commutes with $t$ and
\[
 J(tw,w)=(-c\bar w,\bar t\bar w)=(t\bar t\bar w,\bar t\bar w)
\]
on the prime-to-$q$ kernel. On $G$, the operators and their adjoints preserve $S$, hence also $S^\perp$. Since $qS^\perp\subset S$, both $qI$ and $qJ$ send $G_0$ into $S$. They descend to integral endomorphisms $X,Y$ of $P_t$ over the common field, satisfying
\begin{equation}\label{quat}
 X^2=-q^2,\quad Y^2=-cq^2,\quad XY=-YX,\qquad
 X^\dagger=-X,\quad Y^\dagger=-Y ,
\end{equation}
where $\dagger$ is the Rosati involution of $\mu_t$. The adjoint conditions follow by pullback along the quotient isogeny.

Let $\cQ_{g,q}(N)$ parametrize a ppav of dimension $4g$ with level $N$ and an ordered pair of endomorphisms satisfying \eqref{quat}. We take the reduced parameter scheme.
\begin{prop}\label{dim}
These schemes are of finite type, quasi-finite over $\A_{4g}(N)$ and of dimension at most $\binom{2g}{2}$. Every positive-dimensional irreducible geometric subvariety is of general type.
\end{prop}
\begin{proof}
On the universal ppav with polarization $\mu$ use the relatively ample line bundle $(1,\mu)^*\mathcal P^{\otimes 2}$, with $\mathcal P$ the Poincar\'e bundle. It induces $4\mu$. The pullbacks under $X,Y$ have numerical classes $q^2,cq^2$ times its class, respectively. Thus the graphs have fixed Hilbert polynomials for the external product bundle by Riemann--Roch. Use the graph loci of the two relative Hilbert schemes and impose the homomorphism conditions and \eqref{quat}. This gives finite type. Each geometric fiber is finite by positive definiteness of the Rosati norm on the endomorphism lattice. Since $N>12(4g)$, the general-type assertion follows from Brunebarbe \cite[Theorem 1.6]{Br} for the closure of the image and generically finite pullback in characteristic zero.

For the dimension work at a general smooth complex point of a component, where the differential to Siegel space in local period coordinates is injective by generic separability. The endomorphisms are locally constant in a trivialization of the rational local system. Put $I=X/q$, $J=Y/q$ on cohomology, and let $F=H^{1,0}$. If $W$ denotes the $i$-eigenspace of $I$ in $F$, then $F=W\oplus JW$ and $\dim W=2g$. A first-order deformation in Siegel space gives a symmetric form $B$ on $F$. Preservation of the Hodge subspace by $T=I,J$ gives
\[
 B(Tx,y)+B(x,Ty)=0 .
\]
Indeed the infinitesimal graph map $F\to F^\vee$ intertwines $T$ and its negative transpose by skew-adjointness. For $I$ this kills both diagonal blocks. For $J$ it says that the remaining block $(x,y)\mapsto B(x,Jy)$ on $W$ is alternating. This bounds the dimension as claimed.
\end{proof}

Thus \eqref{four} holds with $C_{q,4}=C_{\cQ_{g,q}(N)}(u_{q,4})$ as well. The dimension bound equals $\dim\A_{2g-1}$. In this formulation the largest parameter-space dimension, including the last comparison, is at most $\dim\A_{3g}$, or $\dim\A_{2g}$ using ERH.

\subsection{Arithmetic inputs}
The reductions take fieldwise bounds as inputs. For qualitative bounds, weak Bombieri--Lang suffices by the uniformity argument of \cite[Lemma 5.1]{Goel} applied to the high-level spaces, using \cite{Br}. One may split finitely many geometric components over a fixed field extension and sum the bounds there. For a fixed compositum $Lk'$ one has $[Lk':k']\le[L:\Q]$.

For clarity, an effective input sufficient here is the following geometric form of uniform counting, motivated by \cite{Count}. Given a finite affine presentation over a number field and a degree bound, supply a computable fieldwise point bound whenever every positive-dimensional irreducible geometric closed subvariety is of general type. Apply this separately to a finite affine cover of each indicated space and sum. Open subvarieties inherit the hypothesis by taking closures. One may use only full Siegel spaces if presentations for the marked loci are unavailable. We treat the counting input as a premise and make no assertion about feasible numerical sizes. Likewise Theorem~\ref{square} states explicitly the analytic input it uses, for which see also \cite{ERH}.

\subsection{Returning to dimension \texorpdfstring{$g$}{g}}
Let $m\le M$, with $M$ an integer at least one. Trivialize the Galois action on $D_0$ and quotient by one Lagrangian. Since $|D_0|\le M^{2g}$, we obtain an isogeny $\pi:A\to P$ of degree $n\le M^g$ to a ppav over a field of absolute degree at most $d'=db_0(M^{2g})!$. For the field obtained by adjoining $P[N]$ use the degree bound
\[
 u'=d'|\GL_{2g}(\Z/N)|.
\]
It contains $\zeta_N$, and every geometric endomorphism of $P$ is defined there. Indeed $\End(P_{\overline K})/3$ injects into the endomorphisms of $P[3]$ by factorization through $[3]$. Apply the torsion-free congruence kernel observation to the finite Galois action.

Consequently each geometric principal polarization on $P^j$ is defined over this field by comparison with the product polarization. Its $N$-torsion admits a symplectic marking there. Distinct geometric classes give distinct level points. For $j=2$, Theorem~\ref{square} over $\overline K$ gives
\[
 \delta(P/\overline K)\le
 \big(C_{\A_{2g}(N)}(u')/c_g\big)^{4r_g(r_g-1)}
\]
under ERH. For $j=3$, the cube comparison in the proof of \cite[Proposition 5.4]{Goel}, with $C=\max(1,C_{\A_{3g}(N)}(u'))$, gives
\[
 \delta(P/\overline K)\le(2g)^{r_g}(4C^2-1)^{r_g(r_g-1)} .
\]
The latter use needs only the point bound as arithmetic input.

Conjugation by $\pi$ identifies the rational endomorphism algebras and their homology traces. In these coordinates $n\End(P_{\overline K})\subseteq E=\End(A_{\overline K})$, since $n\pi^{-1}$ is integral. Thus, writing $s_0=\operatorname{rank}E$,
\[
 \delta(A/\overline K)\le n^{2s_0}\delta(P/\overline K).
\]
Finally the image $\Gamma$ of Galois on $E$ has order at most $B_g$ and preserves the trace pairing, as is seen on a Tate module. The lattice $E^\Gamma\oplus\ker(\sum_{\sigma\in\Gamma}\sigma)$ is orthogonal and contains $|\Gamma|E$. The trace form is nondegenerate by Rosati positivity, and the absolute determinant of the complementary lattice is a positive integer. Therefore
\[
 \delta(A/K)\le B_g^{2s_0}\delta(A/\overline K).
\]
This proves Theorem~\ref{reduction}.

\section{Why the fourth power occurs}\label{fourth}
We now prove Theorem~\ref{sharp}. The minimality used in the following argument is over the entire ground-field isogeny class. In Lemma~\ref{packing} it was over the polarizations of a single geometric variety.

\subsection{Sufficiency over any field of characteristic zero}
Choose a polarized $(B,\lambda)$ of smallest polarization degree in the $k$-isogeny class of $A$. The set is nonempty by projectivity. Write $G=\ker\lambda$ and $m=\exp G$. If $\ell^2\mid m$, then $[m/\ell]G$ is a nonzero stable isotropic subgroup, since $m\mid(m/\ell)^2$. Descent to the quotient strictly lowers the degree. Hence $m$ is squarefree.

Choose $a^2+b^2\equiv-1\bmod m$ by the split or nonsplit norm calculation of Lemma~\ref{norm} at each odd prime, the solution $(1,0)$ at $2$, and the Chinese remainder theorem. The graph of multiplication by $a+ib$ on $G^2$ is a stable Lagrangian for the product polarization on $B^4$. The quotient gives a ppav isogenous to $A^4$ over $k$. Taking products proves sufficiency for all multiples of four.

\subsection{A local criterion}
Let $F$ now denote a positive definite symmetric rational $r$ by $r$ matrix. A lattice is self-dual for $F$ if it equals its dual for the corresponding form.
\begin{lemma}\label{local}
Let $p\equiv3\bmod4$ be prime. If $\det F$ is a square in $\Q_p$ and both $F$ and $pF$ admit self-dual $\Z_p$-lattices in $\Q_p^r$, then $4\mid r$.
\end{lemma}
\begin{proof}
Let $M$ be self-dual for $F$, and $P$ for $pF$. Write $P=\bigoplus_i\Z_p p^{a_i}v_i$ for some basis $(v_i)$ of $M$. Its $F$-dual has elementary exponents $-a_i$ relative to $M$ by using the dual basis. This dual equals $pP$, whose exponents are $1+a_i$. Thus the multiset of $a_i$ is invariant under $a\mapsto-1-a$. In particular $r=2t$ with exactly $t$ negative exponents.

For two negative exponents, integrality of $pF$ on $P$ gives
\[
 v_p(F(v_i,v_j))\ge-1-a_i-a_j\ge1 .
\]
The corresponding $t$ vectors span a totally isotropic subspace modulo $p$. In a basis beginning with them the reduced Gram matrix has blocks $\left(\begin{smallmatrix}0&C\\C^t&B\end{smallmatrix}\right)$, of determinant $(-1)^t\det(C)^2\ne0$. The determinant in the basis of $M$ is a square unit, so $t$ is even.
\end{proof}

For later use, a self-dual lattice for $F$ over $\Z_\ell$ implies $v_\ell(\det F)$ even by change of basis. Multiplication of a form by a local unit has no effect on self-duality. For an integer $B\ge1$ set $s=\max(B,3)$ and choose a prime
\begin{equation}\label{choice}
 p>s,\qquad p\equiv-1\pmod{8\prod_{3\le\ell\le s,\ \ell\ {\rm prime}}\ell}.
\end{equation}
This is possible by Dirichlet's theorem. Quadratic reciprocity gives $(\ell/p)=1$ for every prime $\ell\le s$, including $2$, while $(-1/p)=-1$. Consequently if $F$ has self-dual lattices for every $\ell>s$, then $\det F$ is a square in $\Q_p$. Indeed its positive rational square class is supported on primes at most $s$.

We will use two elementary lattice observations. An orthogonal projection preserving a self-dual lattice splits it into an orthogonal sum of self-dual lattices. Also, if a lattice in $\Q_\ell^a\otimes V$ is stable under all matrix units on the first factor, it equals $\Z_\ell^a\otimes M$ for a lattice $M\subset V$. The diagonal units split the coordinates and the off-diagonal units identify them. If the first factor has a unimodular form, self-duality for the tensor product is then equivalent to self-duality of $M$.

\subsection{Prescribed dimension over a function field}\label{generic}
Fix $g\ge2$ and choose $p$ by \eqref{choice}. Let $\Lambda$ have basis $e_i,f_i$ for $1\le i\le g$, with alternating form $E$ the orthogonal sum of planes of weights $1,\ldots,1,p$, so $E(e_i,f_i)$ is the corresponding weight. Take a connected complex fine moduli space of polarized abelian varieties of this type with full symplectic level $3$, fixing $\zeta_3$ and an isometry of the reduced form with the standard one. Let $k$ be its function field and $A$ the generic fiber of the universal family. The integral homology monodromy is
\[
 \Gamma=\{\gamma\in\operatorname{Aut}(\Lambda,E):\gamma\equiv1\bmod3\}.
\]
Indeed the space of compatible marked complex structures is Siegel upper half space, which is simply connected, and retaining just the level gives the quotient by this torsion-free group. See \cite[\S2]{Gao} for the moduli setup and \cite[Proposition 1.3.2 and Theorem 2.3.1]{GN} for the period description.

Suppose $[L:k]\le B$ and $A_L^r$ admits an isogeny to a ppav over $L$. We may orient the isogeny this way by clearing denominators of its inverse. Spread out the data over a connected finite \'etale cover of degree $[L:k]$ of a nonempty open of the base, shrinking if necessary. Removing a proper closed algebraic subset of the smooth base leaves a surjection on fundamental groups, by perturbing loops off a stratification of real codimension at least two. Thus the monodromy subgroup $\Gamma'$ has index at most $B$. In particular $\gamma^{B!}\in\Gamma'$ for every $\gamma\in\Gamma$, by the coset action.

Transport the integral homology lattice of the target back by the rational isogeny. We obtain a $\Gamma'$-stable lattice in $\Lambda_\Q\otimes\Q^r$ self-dual for the pulled-back alternating form $\Psi$. The form is $\Gamma'$-invariant. For $v\in\Lambda$ put $N_v(x)=E(x,v)v$. Since $N_v^2=0$ and $1+3N_v\in\Gamma$, the subgroup contains $1+3B!N_v$. Every rational endomorphism commuting with $\Gamma'$ therefore preserves all lines $\Q v$ for $v\ne0$, and is scalar. Writing each block of $\Psi$ as $E(Tx,y)$ shows
\[
 \Psi=E\otimes F
\]
with $F$ symmetric rational. Restricting the polarization along each nonzero integral column of copies of $A$ gives $z^tFz>0$ for $0\ne z\in\Z^r$. By density and nondegeneracy $F$ is positive definite.

On \emph{each} plane the two integral shears $1+3e_{12},1+3e_{21}$, extended by the identity, belong to $\Gamma$ regardless of its weight. At every $\ell>s$ subtract the identity from their $B!$-th powers and divide by the unit $3B!$. This yields the two off-diagonal matrix units on each plane preserving the transported $\Z_\ell$-lattice. Their products give the diagonal units. The first and last planes therefore supply self-dual lattices for $F$ and $pF$, respectively, even at $\ell=p$. No division by the weight $p$ is involved. Now \eqref{choice} and Lemma~\ref{local} give $4\mid r$.

\section{Arithmetic examples from trace kernels}\label{arithmetic}
Take the elliptic curve
\[
 E/\Q:\qquad y^2+y=x^3-x .
\]
It has discriminant $37$, is non-CM and has full mod-$\ell$ image for every prime $\ell$ by Serre \cite[\S5.5.6, p.~310]{Serre}. We use these single-prime statements separately.

For a degree-$n$ number field $T$ with Galois closure group $S_n$ let
\[
 A_T=\ker\big(\operatorname{Res}_{T/\Q} E_T\xrightarrow{\ \mathrm{Tr}\ }E\big),
 \qquad W=\{x\in\Z^n:\ \textstyle\sum x_i=0\}.
\]
Over the closure the map is addition, with connected kernel $E^{n-1}$. The lattice of copies is the permutation augmentation lattice $W$. The restriction $\lambda$ of the product polarization is given by the dot product on $W$, with Gram matrix $1_{n-1}+\mathbf 1\mathbf 1^t$ in the difference basis (here $1_{n-1}$ is the identity and $\mathbf 1$ the column of ones). Its elementary divisors are $1,\ldots,1,n$, since its cokernel is cyclic of order $n$. See \cite{SZ} for this lattice construction and \cite{Howe} for related trace kernels. The erratum in \cite{Howe} discusses an obstruction for a specified product pairing. In what follows the pullback pairing may vary.

If the permutation action over $L$ is doubly transitive, then $\End_L^0(A_T)=\Q$. Indeed $\End_{\overline\Q}(E)=\Z$, and an equivariant endomorphism of $W_\Q$ extends by zero on the constant line. Its matrix on $\Q^n$ is constant on the diagonal and off the diagonal separately. Thus any pullback of a principal polarization along an $L$-isogeny on $A_T^r$ has the form $\lambda^{\times r}F$ with $F$ symmetric rational and positive definite, by restriction to columns as before.

At each $\ell$, pulling the target Tate lattice back along the rational isogeny gives a Galois-stable self-dual lattice for
\begin{equation}\label{tensor}
 \langle\ ,\ \rangle_E\otimes(\text{dot product on }W)\otimes F
 \quad\text{on}\quad V_\ell E\otimes W_{\Q_\ell}\otimes\Q_\ell^r .
\end{equation}
The first pairing is the perfect alternating Weil pairing on $T_\ell E$ with its Tate twist. Choosing a generator of $\Z_\ell(1)$ is harmless for lattice duality.

Here is a useful independence argument. Suppose a prime $q\ne\ell$ of good reduction for $E$ has inertia containing a transposition on the embeddings of $T$. In the joint permutation and Tate representation the image then contains $(\text{transposition},1)$. Conjugating gives $S_n\times1$, hence also $1\times\rho_{E,\ell}(G_\Q)$ by cancelling the first coordinate. Over $[L:\Q]\le B$ the image contains the $B!$-th powers of these elements. For $\ell>B$, lifts of the two elementary unipotents modulo $\ell$ raised to $B!$ still give nonzero elementary parameters. Subtracting the identity and multiplying yields all matrix units modulo $\ell$. The $\Z_\ell$-algebra on $T_\ell E$ generated by this independent action is the full matrix algebra by Nakayama's lemma. We can thus split the first factor off \eqref{tensor} by the lattice observations above.

\subsection{An abelian surface and every higher dimension over \texorpdfstring{$\Q$}{Q}}
Take $T=\Q[X]/(X^3-X-2)$. The polynomial is irreducible by the rational root test and has discriminant $-104=-2^3\cdot13$. Its group is $S_3$. The sign field is ramified at both $2$ and $13$, so at each prime inertia contains a transposition. For each $\ell$ choose a prime in $\{2,13\}$ distinct from $\ell$. The independence argument applies with $B=1$.

At odd $\ell$, the projectors $(1\pm(12))/2$ on $W$ split off the orthogonal lines generated by $(1,1,-2)$ and $(1,-1,0)$ of squared lengths $6,2$. Therefore $F$ admits a self-dual lattice at all odd primes, and $3F$ admits one at $3$. At $2$, the action of $S_3$ on $W/2W$ permutes the three nonzero vectors faithfully, giving $\GL_2(\F_2)$. Its group algebra yields all matrix units modulo $2$, hence integrally over $\Z_2$ by Nakayama. The dot product has determinant $3$, a unit here. Splitting off this factor gives a self-dual lattice for $F$ at $2$ too. Thus $\det F$ is a positive rational number with every valuation even, hence a square. Apply Lemma~\ref{local} at $3$.

For arbitrary $g>2$ take $A_T\times(E^{(35)})^{g-2}$, with $E^{(35)}$ the quadratic twist by $35$. At each $\ell$ choose one of $5,7$ different from $\ell$. Both primes are unramified for the permutation representation and of good reduction for $E$. Inertia supplies an operator acting by $+1$ on $A_T$ and $-1$ on the twist. Thus rational cross homomorphisms vanish and the two rational blocks are orthogonal for each pulled-back polarization. At odd $\ell$ the two blocks split integrally by the sign projectors. At $\ell=2$ use inertia at $13$, which acts trivially on the twist, to obtain a pure $3$-cycle $\sigma$ by conjugation and multiplication of transpositions. Then $(1+\sigma+\sigma^2)/3$ projects integrally onto the twist block. The $A_T^r$ block of the transported lattice is therefore self-dual at every prime, and the same proof applies.

\subsection{All extensions of bounded degree, with varying dimension}
Choose $p$ by \eqref{choice} and let $h$ be a monic integral lift of an irreducible polynomial of degree $p-2$ over $\F_3$. Choose a monic degree-$p$ polynomial $f$ Eisenstein at $2$ and congruent to $(X^2-3)h$ modulo $9$ by the Chinese remainder theorem. Put $T=\Q[X]/(f)$. Over $\Z_3$, Hensel factorization lifts the two coprime factors modulo $3$ with the specified reductions modulo $9$. The degree-$p-2$ factor splits over an unramified extension and the quadratic factor has discriminant of valuation one. Thus inertia at $3$ supplies a transposition. The transitive group of prime degree contains a $p$-cycle. Conjugating the transposition by this cycle gives transpositions along a connected graph, so the group is $S_p$.

For $[L:\Q]\le B$, the permutation image contains $A_p$, the alternating group. Indeed it contains every $p$-cycle by the $B!$-power argument, and these generate $A_p$ by simplicity. The same holds for the pure permutation action at each $\ell>s$ by independence at $3$. The action is doubly transitive. After splitting off $T_\ell E$ as above, use the orthogonal projector
\[
 \tfrac14\big(1+(12)(34)-(13)(24)-(14)(23)\big).
\]
Its image on $W$ is the line spanned by $(1,1,-1,-1,0,\ldots,0)$ of squared length $4$. Hence $F$ has a self-dual lattice for every $\ell>s$. At $\ell=p$ average also over the alternating group fixing the last letter, whose order is prime to $p$. Its invariant line is spanned by $(1,\ldots,1,1-p)$ of squared length $p(p-1)$. This gives a self-dual lattice for $pF$ there. The determinant argument following \eqref{choice} and Lemma~\ref{local} finish the proof of Theorem~\ref{sharp}. The dimension in this construction is $p-1$.

\section*{Contributions and use of AI}
Huimin Zheng directed the project and is the submitting contributor. OpenAI Codex and its subagents developed the arguments, searched the literature, wrote the manuscript and performed internal mathematical checks. The project also drew on earlier exploratory work by Google Gemini. The contributor has not independently checked any of the proofs. The internal AI reviews are neither external peer review nor formal verification. The external ERH verification record cited below concerns the analytic input alone.


\begin{thebibliography}{99}
\bibitem{Count}
L.~Alp\"oge et al.,
\href{https://github.com/riccardobrasca/statements_12_07/blob/cf33598912f22fb27710f3dc09dba2623aa1c0af/Statements/UniformBombieriLang.lean\#L86-L102}{\texttt{UniformBombieriLang.Count}},
statement in the \texttt{statements\_12\_07} repository, revision \texttt{cf33598912f2} (2026).
\bibitem{BK}
A.~Brumer and K.~Kramer,
\emph{Paramodular abelian varieties of odd conductor}, \arx{1004.4699}.
\bibitem{Br}
Y.~Brunebarbe,
\emph{A strong hyperbolicity property of locally symmetric varieties},
\arx{1606.03972}, Theorem 1.6 of the preprint.
\bibitem{Conrad}
B.~Conrad, \href{https://math.stanford.edu/~conrad/vigregroup/vigre04/polarization.pdf}{\emph{Polarizations}}, notes, Example 2.2 and Lemma 2.3.
\bibitem{Gao}
Z.~Gao, \emph{Generic rank of Betti map and unlikely intersections},
\arx{1810.12929}.
\bibitem{GN}
A.~Genestier and B.~C.~Ng\^o,
\href{https://wiki.epfl.ch/shimvar/documents/IHESlectures-Genestier-Ngo.pdf}{\emph{Lectures on Shimura varieties}}.
\bibitem{Goel}
D.~Goel,
\href{https://hexagonmath.org/2612.01578v1}{\emph{Weak Bombieri--Lang implies Coleman's endomorphism conjecture in every dimension}},
Hexagon 2612.01578v1 (2026), especially \S\S5--7.
\bibitem{GM}
L.~Greni\'e and G.~Molteni,
\emph{Explicit versions of the prime ideal theorem for Dedekind zeta functions under GRH},
\arx{1312.4463}.
\bibitem{Howe}
E.~W.~Howe, \emph{Isogeny classes of abelian varieties with no principal polarizations}, \arx{math/0002232v3}, including the 2022 erratum.
\bibitem{Milne}
J.~S.~Milne,
\href{https://www.jmilne.org/math/xnotes/AVs.pdf}{\emph{Abelian varieties}},
version of 2 January 2022, Proposition 16.8.
\bibitem{ERH}
OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/384.md}{\emph{Family 384}}, 12 December 2026.
See A.~V.~Sutherland, \href{https://math.mit.edu/~drew/erh/}{\emph{The extended Riemann hypothesis, verification status}}, for the statement and checks.
\bibitem{Serre}
J.-P.~Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques},
Invent. Math. \textbf{15} (1972), 259--331.
\bibitem{SZ}
A.~Silverberg and Yu.~G.~Zarhin, \emph{Polarizations on abelian varieties},
\arx{math/0002253}.
\bibitem{Zarhin}
Yu.~G.~Zarhin, \emph{Abelian varieties, quaternion trick and endomorphisms},
\arx{2010.07995}.
\end{thebibliography}
\end{document}